\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\T}{\mathcal T}
\newcommand{\Rtree}{\mathcal R}
\newcommand{\cH}{\mathcal H}
\newcommand{\cB}{\mathcal B}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dist}{\operatorname{dist}}

\title{The range of the subcritical contact process on trees\\
and extinction in the configuration model}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Consider the contact process on a configuration multigraph with
i.i.d.\ degrees distributed as $D$, conditioned on even total degree.
Assume $0<\E D<\infty$ and $\E[D(D-2)]>0$.
We prove $\log(1+T_{\lambda,n})=o_{\Pp}(\sqrt n)$ for extinction from full
occupancy at every fixed rate strictly below the global survival
threshold on the Galton--Watson tree with the excess degree law.
The expected number of vertices ever infected from the root is finite
both on this unconditioned tree and with one extra root child.
We transfer this estimate to the graph by comparing explorations
up to the first pairing collision or a cutoff on visited degrees.
\end{abstract}

\section{Introduction}

To control extinction from full occupancy we study the \emph{range}
of a single infection, the number of distinct vertices it ever reaches.
Time reversal relates survival from a degree-weighted source to the
total infected degree on the graph.

Let $D\sim\mu$ take nonnegative integer values and assume
\begin{equation}\label{ass}
 0<a:=\E D<\infty,\qquad \E[D(D-2)]>0,
\end{equation}
allowing $+\infty$ in the second condition. Define
\[
 K\sim\nu,\qquad \nu(k)=\frac{(k+1)\mu(k+1)}a\quad(k\ge0),\qquad
 m=\E K=\frac{\E[D(D-1)]}a>1.
\]
The ordinary tree $\T$ has independent offspring counts of law $\nu$.
In $\T_*$ only the root offspring law changes, to that of $1+K$.
Thus its root has the degree law seen from a half-edge,
$\pi(d)=d\mu(d)/a=\nu(d-1)$ for $d\ge1$.

Use independent Poisson clocks for recoveries at rate one per vertex
and arrows at rate $\lambda$ per edge in each direction. Parallel
edges act separately and loops have no effect. The infected set
$\xi_t^U$ consists of vertices reachable from $U$ at time zero by
forward paths to time $t$ avoiding recoveries and making finitely many
jumps along arrows. This gives monotonicity in sources, edges and
arrows. Splitting paths shows that emptiness is absorbing, so survival
can be tested at integer times.

On $\T$ conditioned to be infinite, let $\lambda_g$ be the infimum
of rates giving positive probability, on the given tree, of survival
forever from its root. We take $\inf\varnothing=\infty$ and prove
almost sure constancy below. Write $N,N_*$ for the ranges from the
root, including the root, on the two \emph{unconditioned} trees.

Sample $D_1,\ldots,D_n$ independently from $\mu$, condition on
$L=\sum_i D_i$ being even and pair the labelled half-edges uniformly.
Retain all components, loops and multiple edges of the resulting
$G_n$. Call $n$ admissible if the conditioning has positive probability.
Let $T_{\lambda,n}=\inf\{t:\xi_t^{V(G_n)}=\varnothing\}$.
Unless we fix the environment, probabilities include it and the
clocks. Write $\Pp_n,\E_n$ for the conditioned graph and clock law
and its expectation.

\begin{theorem}\label{main}
Under \eqref{ass}, for each fixed $0\le\lambda<\lambda_g$,
\[
 \E N<\infty,\qquad \E N_*<\infty,\qquad
 \frac{\log(1+T_{\lambda,n})}{\sqrt n}\xrightarrow{\Pp_n}0
\]
as $n$ tends to infinity through all admissible integers.
\end{theorem}

Logarithmic extinction holds for subcritical random regular graphs
\cite{MV}. For general degrees with exponential tails, polynomial
bounds hold at sufficiently small rates \cite{BNNS}, with sharper
estimates under $\E e^{10D}<\infty$ \cite[Theorem~1.3]{NS}.
Nam, Nguyen and Sly \cite[Conjecture~4 and Theorem~5]{NNS} proposed
the tree threshold as the boundary between short and exponentially
long survival and proved the long-survival direction. Jahnel,
L\"uchtrath and M\"onch \cite[Corollary~1.7]{JLM} identified this
boundary on the largest
component. Our bound applies to the whole graph throughout the
strict subcritical interval.

\section{Survival and finite-time exploration}

At rate zero $N=N_*=1$ and $\Pp_n(T_{0,n}>2\log n)\le1/n$.
On any finite graph a unit interval with no arrows and all vertices
recovering occurs eventually almost surely. We use the strong Markov
property of the independent clocks on a fixed graph. At positive rate
a prescribed arrow precedes recovery with probability
$p=\lambda/(1+\lambda)$, giving probability at least $p^l$ of traversing
a given path of length $l$ by successive restarts.

By Galton--Watson theory $q=\Pp(\T\text{ is finite})<1$ is a fixed
point of $f(s)=\E s^K$, even for infinite mean. At fixed positive rate
let $z$ be the probability that $\T$ admits survival with positive
conditional probability. One such child subtree suffices by restart,
so $q\le1-z\le f(1-z)$. Strict convexity gives $1-z=q$ whenever
$z>0$. Taking positive rational rates and using monotonicity proves
almost sure constancy on infinite trees and zero annealed survival
below $\lambda_g$.

\begin{lemma}\label{finite}
Assume $\lambda_g>0$. Then $m<\infty$, $\E D^2=a(1+m)<\infty$,
and on both trees at any fixed finite rate the range from the root
is almost surely finite on every bounded time interval.
\end{lemma}
\begin{proof}
Reaching depth $j$ by time $t$ requires ordered arrows along the
descent even with backtracking. At rate $r$ the expected number of
such tuples per path is $(rt)^j/j!$ by integration over the time
simplex. With at most $B$ children per vertex the hitting probability
is at most $(Brt)^j/j!\to0$. Take all integer $t$.

If $m=\infty$, fix any $\lambda>0$ and keep the first $K\wedge B$
children at each vertex of $\T$. Transmit only downwards from first
infection until next recovery, accepting each child once. Fresh offspring,
recovery and outgoing clocks at each discovery give a Galton--Watson
genealogy of mean $p\E(K\wedge B)$ by linearity despite the shared
parental recovery. For large $B$ this exceeds one. An infinite
genealogy has positive probability and reaches arbitrarily late times
by the pruned-tree bound, forcing $\lambda_g=0$.

Hence $m<\infty$, giving the moment identity. Replace $B^j$ in the
arrow count by the expected level sizes $m^j$ and $(1+m)m^{j-1}$
for $j\ge1$ to conclude.
\end{proof}

Henceforth fix $0<\lambda<\lambda_g$.

\section{The ordinary tree}

\begin{proposition}\label{ordinary}
For $\lambda<r<\lambda_g$ with $r$ finite and $0<s<\log m$,
\[
 \E N\le\frac{\alpha^{-1}-1}{me^{-s}-1},
 \qquad \alpha=1-e^{-(r-\lambda)s}.
\]
\end{proposition}
\begin{proof}
Following branching comparisons in \cite{Huang,NNS}, add independent
arrows of rate $r-\lambda$. Stop the original process at extinction
or its $M$th discovery, whichever comes first. By subcriticality and
Lemma~\ref{finite} this time $\sigma$ is finite and $J=N\wedge M$
vertices have been visited.

For discovery $i$ write $K_i$ for its offspring count, $\tau_i$ for
its time and $U_i$ for the wait until its next recovery, possibly
beyond $\sigma$. Independently assign each potential vertex
(indexed by a finite integer string) offspring, recoveries and
outgoing clocks. Discovery $i$, including its
location and time, is decided using earlier positions alone since the
incoming arrow belongs to the parent. Thus on $\{J\ge i\}$, given the
data used to reach it, $(K_i,U_i)$ has law $\nu\otimes\mathrm{Exp}(1)$.
Consequently
\[
 \E\sum_{i\le J}K_i\ind_{\{U_i\ge s\}}=me^{-s}\E J,\qquad
 \E\sum_{i\le J}K_i=m\E J.
\]
Of the child edges counted in the first sum at most $J-1$ are internal
to the visited tree. On each remaining edge use the first extra arrow
in $(\tau_i,\tau_i+s)$, if any, to start a trial at the child.
The parent stays infected up to that arrow even if it falls after
$\sigma$. Given the original exploration and the additional recovery
information, each eligible edge starts a trial with probability
$\alpha$. The number $Z$ of trials satisfies
\[
 m\E J\ge\E Z\ge\alpha\bigl((me^{-s}-1)\E J+1\bigr).
\]

For each possible finite visited set the event of obtaining it,
the selected edges and their start times use only data assigned to
that set. Decomposing over these countably many sets shows that
conditionally on this record the disjoint selected subtrees retain
independent original laws, even for starts before $\sigma$. Delete
each parent edge, shift the internal clocks to the chosen time and
repeat. The resulting Galton--Watson process has offspring law
$\mathcal L(Z)$. Every start extends a genuine rate-$r$ path. If $\E Z>1$,
positive probability of unbounded depth would imply survival at $r$
by Lemma~\ref{finite}. Thus $\E Z\le1$, giving the stated bound for
$\E J$. Let $M\uparrow\infty$.
\end{proof}

\section{The tree rooted at a half-edge}

\begin{proposition}\label{star}
On $\T_*$ we have $\E N_*<\infty$.
\end{proposition}

\subsection{A common target}

The laws of $K$ and $1+K$ may have disjoint supports. Introduce a
tree law $Q$ with independent offspring of law $\mu$ at the root
$o$ and $\nu$ elsewhere. Write $d_x$ for degree and $|x|$ for depth.
Mean level sizes $am^{j-1}$ for $j\ge1$ give finite range on bounded intervals
as in Lemma~\ref{finite}, from $o$ and hence by restart from any vertex.

For every nonnegative measurable isomorphism-invariant function of
an unrooted tree with two ordered marks,
\begin{equation}\label{mtp}
 \E_Q\sum_y F(T,o,y)=\E_Q\sum_x F(T,x,o).
\end{equation}
Indeed, summing over paths of length $l\ge1$ from $o$ weights
successive degrees $d_0,\ldots,d_l$ by
\[
 a\nu(d_0-1)\prod_{i=1}^{l-1}[(d_i-1)\nu(d_i-1)]\,\nu(d_l-1),
\]
using $d_0$ choices at the root and $d_i-1$ internally. Off-path
branches are independent copies of $\T$, numbering $d_i-1$ at the
ends and $d_i-2$ internally for positive weights. Reversal preserves
this law and weight. The diagonal terms agree.

On a fixed tree let $H(x,y)$ be the probability of ever reaching $y$
from $x$ alone, measurable by approximation in finite balls and times.
Put $h_x=H(x,o)$ and $V(x)=\sum_y H(x,y)$. Restart gives
\begin{equation}\label{hit}
 h_y\ge H(y,x)h_x\ge p^{\dist(x,y)}h_x.
\end{equation}
Biasing $Q$ by $d_o/a$ gives $\T_*$. Apply \eqref{mtp} to
$d_xH(x,y)$ and use \eqref{hit} for each parent and child to get
\begin{equation}\label{target}
 a\E N_*=\E_Q[d_oV(o)]=\E_Q\sum_x d_xh_x
 \le(1+p^{-1})\E_Q\sum_{y\ne o}h_y.
\end{equation}
Indeed, each edge contributes its two endpoint values, bounded by
$(1+p^{-1})h_y$ for its child $y$. No symmetry of $H$ is needed.

For $J\ge1$ with $\Pp(K\ge J)>0$, another application of \eqref{mtp}
gives
\begin{equation}\label{low}
 L_J:=\E_Q\sum_{d_x\le J}h_x
 =\E_Q[\ind_{\{d_o\le J\}}V(o)]\le\frac{\E N}{\Pp(K\ge J)}<\infty.
\end{equation}
Condition $\T$ on at least $J$ root children and retain only the
first $i\le J$ branches. This gives $Q$ conditional on $d_o=i$ when
$\mu(i)>0$, with expected range at most $\E N/\Pp(K\ge J)$ by
monotonicity. Use Proposition~\ref{ordinary}.

For unbounded offspring choose $J$ with $Jp>m$. Each vertex $x$ of degree above
$J$ has at least $J$ children contributing at least $ph_x$ each.
Disjointness of child sets gives
\[
 A_l:=\E_Q\sum_{|x|\le l}h_x\le L_J+(Jp)^{-1}A_{l+1}.
\]
Level sizes give $A_l=O(m^l)$, so after $s$ iterations the remainder
is $O(m^l(m/(Jp))^s)$. Letting $s$ then $l$ tend to infinity gives
$\E_Q\sum_x h_x\le L_J/(1-(Jp)^{-1})$.

\subsection{Comparison with regular balls}

Now let $b=\max\operatorname{supp}\nu\ge2$, $\Delta=b+1$ and
$\theta=\nu(b)$. Degrees are at most $\Delta$. Let $u_j$ be the
probability of ever hitting a specified vertex at distance $j$ on
the infinite $\Delta$-regular tree $\Rtree$, starting from one infection.
If $b^ju_j\le1$ for every $j$ and $\theta<1$, then $m<b$ and
embedding $\T_*$ into $\Rtree$ gives
\[
 \E N_*\le1+(1+m)\sum_{j\ge1}m^{j-1}b^{-j}<\infty.
\]

If $b^ju_j>1$ for some $j$, choose $R_0\ge j$ so that hitting the
center from distance $j$ inside a regular ball of radius $R_0$ has
probability $q_0$ with $\rho=b^jq_0>1$. This follows by symmetry
and finite path witnesses. Necessarily $\theta<1$. Otherwise $\T$
is the rooted $b$-ary tree. Reach a fixed vertex at depth $R_0+1$,
then follow any descent of length $kj$ in $k$ stages of length $j$,
each restricted to the radius-$R_0$ ball about its endpoint. These
balls avoid the root and are regular. Even with overlap, restarting
after each success gives probability $q_0$ for the next stage.
Summing over the $b^{kj}$ endpoints yields
$\E N\ge p^{R_0+1}\rho^k$, contradicting Proposition~\ref{ordinary}.

\subsection{Regions of maximal degree}

Suppose $\rho>1$ as above. Choose $R\ge R_0$ with
$b^j\theta^{b^R-1}<1$. In the $Q$ tree let $B$ consist of vertices
whose descendants through distance $R$, including themselves, all
have degree $\Delta$. Each $x\notin B$ has a witness $y$ of degree
at most $b$ within this descent. Each witness serves at most $R+1$
ancestors, so by \eqref{hit} and \eqref{low},
\[
 U:=\sum_{x\notin B}h_x,\qquad \E_Q U\le(R+1)p^{-R}L_b<\infty.
\]
For $x\in B$ let $Y(x)$ be its descendants at distance $j$. For any
$y\in Y(x)$ the branch toward $y$ through depth $R_0$ coincides
with the corresponding branch of the regular ball about $x$. Until
first hitting $x$ no other branch can be used. Thus $H(y,x)\ge q_0$
regardless of the ancestors of $x$. Since $|Y(x)|\ge b^j$,
\begin{equation}\label{gain}
 \rho h_x\le\sum_{y\in Y(x)}h_y.
\end{equation}

Consider chains in $B$ stepping to descendants at distance $j$.
Assign independent offspring counts to all potential positions
($\Delta$ slots at the root and $b$ elsewhere), keeping the indicated
initial segments. From a fixed position there are at most
$\Delta b^{kj-1}$ possible paths of length $kj$. For a given path
to realize $k$ steps, at each of its $k-1$ intermediate landing
positions all $b-1$ off-path child positions and their next $R-1$
levels must have offspring count $b$. These
$(b-1)\sum_{i=0}^{R-1}b^i=b^R-1$ positions per landing are disjoint
across landings even when $R>j$. The probability of such a chain
from that start is at most
\[
 \Delta b^{kj-1}\theta^{(k-1)(b^R-1)}\longrightarrow0.
\]
Countability gives a finite bound on chain length at every start
almost surely.

Let $B_s$ consist of the starts in $B$ whose longest chain has at most
$s$ vertices, counting the start. Then $B_0=\varnothing$ and
$B_s\uparrow B$. For $x\in B_s$, $Y(x)\cap B\subseteq B_{s-1}$
by prepending $x$. Each vertex has at most one ancestor at distance
$j$, so summing \eqref{gain} gives
\[
 V_s:=\sum_{x\in B_s}h_x,\qquad
 \rho V_s\le U+V_{s-1},\qquad V_s\le U\sum_{i=1}^s\rho^{-i}.
\]
Starting from $V_0=0$ avoids subtracting potentially infinite sums.
By monotone convergence $\E_Q\sum_x h_x\le\rho\,\E_Q U/(\rho-1)$,
which suffices by \eqref{target}.

\subsection{Deterministic offspring}

Finally $\theta=1$ gives $\T_*=\Rtree$ and, by the regular-ball argument,
$u_j\le b^{-j}$. This only bounds the expected range per level.
We instead count departures from the root $z$.

Let $g_t(j)$ be the probability that a given vertex at distance $j$
from a single source is infected at time $t$ on $\Rtree$. We have
$g_t(j)\le b^{-j}$ and $g_t(j)\to0$ for fixed $j$. For the limit,
start at $z$. At the first infection of $x$, try to reach a fixed $y\ne x$
in one time unit, starting the next trial at the first time at or
after the window's end when $x$ is infected. At each such stopping
time the conditional success probability is at least
\[
 c_{xy}=e^{-(d+1)}(1-e^{-\lambda/d})^d,\qquad d=\dist(x,y),
\]
by forbidding recoveries on the path and requiring successive arrows
in successive equal subintervals. The probability of making $k$
trials and failing all is at most $(1-c_{xy})^k$. Thus infection of
$x$ at arbitrarily late times implies an eventual visit to $y$ almost
surely. The former event has probability at most $u_{\dist(z,y)}\to0$ as $y$
recedes. Bounded convergence gives the limit.

Put $w(x)=b^{-\dist(z,x)/2}$ and $w(U)=\sum_{x\in U}w(x)$.
A simple path of length $j$ from $y$ takes $i$ steps toward $z$ then
$j-i$ away. For given $i$ there are at most $(\Delta/b)b^{j-i}$
choices, allowing $\Delta$ for the first outward step, and the weight
ratio is $b^{i-j/2}$. Hence
\[
 \E w(\xi_t^{\{y\}})\le w(y)\frac{\Delta}{b}
 \sum_{j\ge0}(j+1)b^{j/2}g_t(j).
\]
Domination by $\sum_j(j+1)b^{-j/2}$ makes the coefficient of $w(y)$
less than $1/2$ at some time $T$, uniformly in $y$. Reachable sets
from several sources are unions in the same clocks. Conditioning at
successive multiples of $T$ therefore gives
$g_{lT}(0)\le\E w(\xi_{lT}^{\{z\}})\le2^{-l}$.

Let $A_l$ be the event that $z$ is ever infected in $[lT,(l+1)T]$. From the
first such time, including the left endpoint, $z$ stays infected to
the end with probability at least $e^{-T}$, so
$\Pp(A_l)\le e^T2^{-l-1}$. The conditional expected number of outgoing
arrows after that first hit within the interval is at most
$\lambda\Delta T$. Thus the number $C$ of arrows ever leaving $z$
while infected satisfies $\E C\le\lambda\Delta T\sum_{l\ge0}\Pp(A_l)<\infty$.

Each path to a nonroot vertex has a last departure from $z$.
For every counted arrow start a process at its endpoint and time in
the corresponding branch of $\Rtree\setminus\{z\}$. These processes
cover all such visits. Each outgoing arrow time in chronological
order is a stopping time, and whether it counts is then known.
The branch is an ordinary $b$-ary tree, so the conditional expected
range is $\E N$ by restart. Summing over all arrows without selecting
last departures using future information gives
$\E N_*\le1+\E C\,\E N<\infty$. This proves Proposition~\ref{star}.
\hfill$\square$

\section{Exploration of the configuration multigraph}

For $U\subseteq V(G)$ put $W(U)=\sum_{x\in U}(1+D_x)$ and
$c=\lambda-\log(1-e^{-1})$. Use one outgoing clock per half-edge,
including two for each loop. Starting from $U$, forbid all
arrows from $U$ and require a recovery at each of its vertices in
the next unit interval. This event clears the infection and has probability
\begin{equation}\label{clear}
 e^{-\lambda\sum_{x\in U}D_x}(1-e^{-1})^{|U|}\ge e^{-cW(U)}.
\end{equation}

\begin{proposition}\label{mass}
Fix $\gamma>0$, set $k=\lceil\gamma\sqrt n\rceil$ and
$t=\lceil n^2e^{2ck}\rceil$. Then
\[
 M_t(G_n):=\E_n[W(\xi_t^{V(G_n)})\mid G_n]=o_{\Pp_n}(\sqrt n).
\]
\end{proposition}

On $\T_*$ let $S_j$ sum the degrees at the first $j$ discoveries
when $N_*\ge j$, and put $S=S_{N_*}$. Each discovery is decided
before reading its degree, of law $\pi$ even at the root. Thus
$\E S=(1+m)\sum_{j\ge1}\Pp(N_*\ge j)<\infty$ by Proposition~\ref{star}.
Since $k\ind_{\{S\ge k\}}$ and $(S\wedge k)^2/k$ tend to zero and
are bounded by $S$,
\begin{equation}\label{tails}
 \Pp(S\ge k)=o(k^{-1}),\qquad \E[(S\wedge k)^2]=o(k).
\end{equation}

Under independent degrees the event $E_n$ of even total has probability
$(1+(\E[(-1)^D])^n)/2\ge c_0>0$ for all large admissible $n$,
including even $n$ for purely odd degrees. Fix $A>0$ and put
$\cH=\{L\ge an-A\sqrt n\}$. Lemma~\ref{finite} and Chebyshev give
\begin{equation}\label{good}
 \Pp_n(\cH^c)\le\operatorname{Var}(D)/(c_0 A^2).
\end{equation}

\subsection{Comparison up to a discovery}

Start at vertex $1$. Query a still unpaired half-edge only when it
emits an arrow from an infected vertex. Choose its partner uniformly
among the other unpaired half-edges and keep the edge thereafter.
Given degrees, every answer has equally many matching completions.
Since queries use only clocks and past answers, induction gives the
preassigned uniform matching law. Unvisited vertices have all
half-edges unpaired, as being chosen causes immediate infection.

Stop on a query returning to any visited vertex (a collision,
including loops), or at the first discovery, possibly the root,
where the visited degree sum reaches or exceeds $k$. Let $\cB$ denote
either stop before extinction. Weight by $D_1$, so only positive
starting degrees matter and each discovery adds at least one.

\begin{lemma}\label{prefix}
Let $F_j$ be any nonnegative measurable function of the history
through discovery $j$ without collision or earlier cutoff, zero if
unreached. Record discovery order, degrees, tree edges and used clocks
only. Erase vertex labels and move each incoming half-edge to first
place in a fixed local ordering, forgetting its old index. On $\T_*$
use the same record and cutoff. Uniformly for $1\le j\le k$,
\[
 \E_n[D_1\ind_{\cH}F_j]\le C_{A,\gamma}\E_{\T_*}F_j
\]
for large admissible $n$, with tree expectation including clocks.
\end{lemma}
\begin{proof}
Prescribe positive degrees $d_1,\ldots,d_j$ in discovery order.
Simulate by joining each query to a fresh vertex of the next degree.
Write $I_j$ for the resulting clock integral of $F_j$, including zero
for earlier extinction or cutoff. On the tree, unused child edges
serve as unpaired half-edges. The contribution for these degrees is
$I_j\prod_{i=1}^j\pi(d_i)$.

Fix all degrees with even total on $\cH$ and distinct labels
$i_1=1,i_2,\ldots,i_j$ of the prescribed degrees. Before query $s$
there are $s-1$ exposed pairs, so label $i_{s+1}$ has conditional
probability $d_{s+1}/(L-2s+1)$. Its incoming half-edge is then uniform.
Reordering preserves the fresh clock law since no data there were
used. Between queries only visited vertices' recoveries and outgoing
clocks are needed, exactly as in the simulation. Integrating these
segments successively gives the contribution for these labels before
weighting as
\[
 I_j\prod_{s=1}^{j-1}\frac{d_{s+1}}{L-2s+1}.
\]
On $\cH$ all denominators exceed $b_n=an-A\sqrt n-2k\ge an/2$
for large $n$. Replace them by $b_n$ before dropping the indicators
of $\cH$ and $E_n$ in the independent degree integral. Retain the
factor $1/\Pp(E_n)$. Summing over at most $n^{j-1}$ label choices,
the coefficient of $I_j$ including $D_1$ is bounded by
\[
 \frac{n^{j-1}\prod_{i=1}^j d_i\mu(d_i)}{c_0 b_n^{j-1}}
 =\frac a{c_0}\left(\frac{an}{b_n}\right)^{j-1}\prod_{i=1}^j\pi(d_i).
\]
Since $k\log(an/b_n)\le k(A\sqrt n+2k)/b_n=O_{A,\gamma}(1)$,
summing over degrees proves the claim without restricting the last
degree, even for $j=1$.
\end{proof}

\subsection{From one infection to full occupancy}

\begin{proof}[Proof of Proposition~\ref{mass}]
Split cutoff crossings by discovery index $j\le k$. The corresponding
tree events partition $\{S\ge k\}$. For collisions, write $S_j$ also
for the graph sum just after discovery $j$. If $S_j<k$, given degrees
and history, the next query, if made, has a uniform partner even
given the querying half-edge. Among $L-2j+1$ candidates exactly
$S_j-2(j-1)-1$ belong to visited vertices. On $\cH$ the collision
probability is thus at most $S_j/b_n$. Summing over the last discovery
before collision and applying Lemma~\ref{prefix} at each discovery,
\begin{align*}
 \E_n[D_1\ind_{\cH}\ind_{\cB}]
 &\le C_{A,\gamma}\left(\Pp(S\ge k)+\frac2{an}
       \E_{\T_*}\sum_{j=1}^{N_*}S_j\ind_{\{S_j<k\}}\right)\\
 &\le C_{A,\gamma}\left(\Pp(S\ge k)+\frac2{an}\E[(S\wedge k)^2]\right)
 =o(n^{-1/2}).
\end{align*}
Indeed at most $S\wedge k$ terms contribute, each at most $S\wedge k$,
and \eqref{tails} applies.

Fix the matching. For $D_1>0$, before either stop all infected
vertices have positive degree, so $W\le2k$. At each integer time
with this history, the event in \eqref{clear}
clears the process without a query with probability at least
$e^{-2ck}$. Survival to $t$ without a stop thus has probability at
most $(1-e^{-2ck})^t\le e^{-n^2}$. Writing $s_x(G,t)$ for survival
to $t$ from $x$ alone and charging stopped histories in full gives
\[
 \E_n[\ind_{\cH}D_1s_1(G_n,t)]
 \le\E_n[D_1\ind_{\cH}\ind_{\cB}]+(a/c_0)e^{-n^2}=o(n^{-1/2}).
\]
Reversing time on $[0,t]$ and all arrows preserves the clock law,
turning paths from full occupancy to $(x,t)$ into paths from $x$
to time $t$. Thus $M_t(G)=\sum_x(1+D_x)s_x(G,t)$. Isolates
contribute $e^{-t}$ each. Elsewhere $1+D_x\le2D_x$, so exchangeability
gives
\[
 \E_n[\ind_{\cH}M_t(G_n)]\le ne^{-t}
 +2n\E_n[\ind_{\cH}D_1s_1(G_n,t)]=o(\sqrt n).
\]
Apply Markov's inequality at fixed $A$, then let $A\to\infty$ in
\eqref{good}.
\end{proof}

\section{Extinction}

\begin{proof}[Proof of Theorem~\ref{main}]
The zero-rate case and both tree assertions are proved above. Given
$\varepsilon>0$, take $\gamma=\varepsilon/(8c)$ in Proposition~\ref{mass}.
With probability tending to one $M_t(G_n)\le k$. Fix such a graph.
From any state, monotonicity and Markov's inequality give $W\le2k$
after time $t$ with probability at least $1/2$. By \eqref{clear},
conditionally on the past at each block start, extinction within
$t+1$ units has probability at least $e^{-2ck}/2$. Survival through
$t$ blocks thus has probability at most
$(1-e^{-2ck}/2)^t\le e^{-n^2/2}$. Since
$\log(1+t(t+1))=4ck+4\log n+o(1)$, for large admissible $n$,
\[
 \Pp_n\bigl(\log(1+T_{\lambda,n})>\varepsilon\sqrt n\bigr)
 \le\Pp_n(M_t(G_n)>k)+e^{-n^2/2}\to0.
\]
\end{proof}

Proposition~\ref{ordinary} needs a strictly larger subcritical rate.
A polynomial bound throughout the strict subcritical interval remains
a separate question.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}